\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,microtype,array}
\usepackage[letterpaper,textwidth=384pt,textheight=621pt,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194969}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}

\newcommand{\one}{\mathbf1}
\newcommand{\T}{\mathsf T}
\newcommand{\HH}{\mathsf H}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\BB}{\mathrm{Ber}}

\title[Testing separation from collision bits]{The cost of testing separation\\
from common-root collision bits}
\author{Feiyan (Luka) Luo}
\address{Independent researcher, Luxembourg}
\date{31 December 2026}

\begin{document}
\begin{abstract}
An observer wants to decide whether a symmetric half-lazy Markov
chain on $N$ states is well mixed in separation at a prescribed
time $T$, but can only run several independent copies of the chain
from a common starting state and learn one bit: whether they all
ended at the same state. We determine the cost of this problem. With
$H_N=(N\log^2(2N))^{1/3}\log(2N)$, distinguishing minimum density at most
$1/96$ from at least $1/24$ at time $T$ with error $\delta$ costs
between $e^{cH_N}\log(1/\delta)$ and $e^{CH_N}\log(1/\delta)$, for
every $T$ and for adaptive randomized strategies, whether the cost
is counted in trials, in walks, or in transitions in units of $T$. The lower bound comes
from a pair of chains with three eigenvalues, identical
return probabilities and identical coincidence probabilities of all
orders up to $c(N\log^2(2N))^{1/3}$ from every state and at all times,
built from two orthogonal projections. When the stationary law is
unknown with smallest mass at least $\alpha$, the cost is
$\exp(\Theta(R\log(1/\alpha)))\log(1/\delta)$ with
$R=\min\{N,(\log^2(2N)/\alpha)^{1/3}\}$, for each fixed gap. We also
show that the leading logarithm of the cost equals that of the
reciprocal of the best single-trial squared Hellinger distance per
unit cost against the worst pair of chains, so that adaptivity does
not help to leading order. All four theorems are formalized in
Lean~4 with Mathlib; for the last one we give only an outline of
the written proof.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

\subsection{The problem}
How much does it cost to check that a Markov chain has mixed, when
the chain can only be observed through a narrow window? If the
states visited by the chain can be read, a single long trajectory
suffices to estimate the relaxation and mixing times of a reversible
chain on $N$ states with a number of steps polynomial in $N$ and in
the relaxation time \cite{HKLPSW,WK}, and independent samples of the
state at a given time allow closeness to stationarity to be tested
with a number of samples that is sublinear in $N$ \cite{BFRSW}. The
tests of the second kind rest on counting \emph{collisions}, pairs
of samples that coincide; collision statistics are also behind the
tests of uniformity \cite{Paninski,DGPP} and the test
of expansion of Goldreich and Ron \cite{GR}. In all of these the
observer sees the samples, so that any two of them can be compared.

This paper studies the opposite extreme, in which a collision is
the only thing that can be observed. In one trial the observer
picks a starting state $x$, a number $j$ of copies and times
$t_1,\ldots,t_j$, runs $j$ independent copies of the chain from $x$
for those times, and learns a single bit: whether all the copies
ended at the same state. Nothing else is revealed, and each trial
uses fresh walks. The bit is one with probability
\[
       M_x(P;t_1,\ldots,t_j)=\sum_y\prod_{i=1}^jP^{t_i}(x,y),
\]
a \emph{coincidence probability} of the chain. The observer may
choose trials adaptively and at random and may stop at any time.

The quantity to be tested is the separation distance at a
prescribed time $T$, equivalently the minimum density
$m_P(T)=N\min_{x,y}P^T(x,y)$ of a symmetric chain on $N$ states.
Separation is the hardest of the standard distances for this model:
it depends on the smallest entry of a row of $P^T$, whereas
coincidence probabilities are power sums of rows and are dominated
by the large entries. In the companion paper \cite{Luo27} we
determined what the \emph{exact} values of the coincidence
probabilities determine. With $R_N=(N\log^2(2N))^{1/3}$, the row
power sums of order up to a constant times $R_N$ determine the
smallest entry of a row up to an error of order $1/N$, and no
smaller order does. That paper leaves open what happens when the
probabilities must be estimated from samples
\cite[Section~14, Problem~1]{Luo27}. The present paper answers this
question for the problem of testing a gap in $m_P(T)$.

\subsection{Results}
A \emph{chain} is an irreducible symmetric stochastic matrix with
all diagonal entries at least $1/2$. The cost of a trial is one, or
its number $j$ of walks, or its number of transitions divided by
$T$; the statements below hold for each of these. Precise
definitions are in Section~\ref{sec:model}. Let
\[
              H_N=R_N\log(2N)=(N\log^2(2N))^{1/3}\log(2N).
\]

\begin{maintheorem}[Sharp order of the cost]\label{main:A}
For all large $N$, every integer $T\ge1$ and every
$0<\delta\le1/4$, the least cost of a strategy that decides
between $m_P(T)\le1/96$ and $m_P(T)\ge1/24$ with error at most
$\delta$ on all chains with $N$ states lies between
$e^{cH_N}\log(1/\delta)$ and $e^{CH_N}\log(1/\delta)$, where
$c,C>0$ are absolute constants. This holds for the worst expected
cost and for hard caps on the cost, for adaptive randomized
strategies. The upper bound uses only trials with all times equal to
$T$ and at most $CR_N$ walks.
\end{maintheorem}

\begin{maintheorem}[The hard pair]\label{main:B}
For all large $N$ there are two chains on $N$ states of the form
$K_\pm=(1-a)I+a\Pi+(a/\tau)E_\pm$, where $a=1/8$, $\tau=10^6$,
$\Pi$ is the uniform projection and $E_\pm$ are orthogonal
projections annihilating constants, with the following properties.
They have the same three eigenvalues with the same multiplicities
and the same return probabilities. Their coincidence probabilities
$M_x(\,\cdot\,;t_1,\ldots,t_j)$ agree for every state $x$, all times
and all orders $j\le c_0R_N$. Their minimum densities at time one
are at least $1/24$ and at most $1/96$. The slowed chains $(1-1/T)I+K_\pm/T$ have the same properties at
time $T$, and this pair attains the lower bound of
Theorem~\ref{main:A}.
\end{maintheorem}

\begin{maintheorem}[Unknown stationary law]\label{main:C}
Consider irreducible reversible half-lazy chains on $N$ states
whose stationary law $\pi$ is unknown except for
$\min\pi\ge\alpha$, where $0<\alpha\le1/N$, and let
$m_P(T)=\min_{x,y}P^T(x,y)/\pi(y)$. For each fixed
$0<\eta\le1/24$, all large $N$, every $T\ge1$ and every
$0<\delta\le1/4$, the least cost of deciding between
$m_P(T)\le\eta/4$ and $m_P(T)\ge\eta$ with error at most $\delta$
lies between $e^{cRD}\log(1/\delta)$ and $e^{CRD}\log(1/\delta)$,
where
\[
   D=\log(1/\alpha),\qquad
   R=\min\Bigl\{N,\Bigl(\frac{\log^2(2N)}{\alpha}\Bigr)^{1/3}\Bigr\},
\]
and $c,C>0$ depend only on $\eta$. This holds for each of the
three charging rules, for expected cost and for hard caps.
\end{maintheorem}

\begin{maintheorem}[Variational characterization]\label{main:D}
Fix one of the three charging rules, and discard the trials whose
answer is deterministic. Let $I_T$ be the infimum, over pairs of chains on $N$ states with
$m_P(T)\le1/96$ and $m_Q(T)\ge1/24$, of the supremum over trials of
the squared Hellinger distance between the two laws of the bit,
divided by the cost of the trial. Then, as $N\to\infty$ and
uniformly in $T\ge1$ and $0<\delta\le1/4$, the least cost
$\mathcal C_T(\delta)$ satisfies
\[
   \log\bigl(\mathcal C_T(\delta)/\log(1/\delta)\bigr)
               =(1+o(1))\log(1/I_T).
\]
This holds for expected cost and for hard caps. The upper bound is
attained by nonadaptive strategies and the lower bound by a single
disclosed pair of chains.
\end{maintheorem}

Theorems~\ref{main:A} and~\ref{main:B} are
Theorems~\ref{th:cost} and~\ref{th:exact}, Theorem~\ref{main:C} is
Theorem~\ref{th:fixed}, and Theorem~\ref{main:D} is
Theorem~\ref{th:variational}, which is accompanied by a finite
criterion (Theorem~\ref{th:dictionary}). For
Theorems~\ref{main:A} to~\ref{main:C} we give complete proofs. For
Theorem~\ref{main:D} we give the statement in the form in which it
was verified in Lean, and an outline of the proof.

The exponent $H_N$ has a simple interpretation. A coincidence
probability of order $j$ at a time at which the chain is nearly
mixed is of size about $N^{-(j-1)}$, so that estimating it to a
useful relative accuracy takes about $N^{j-1}$ trials. By
\cite{Luo27}, orders up to a multiple of $R_N$ are needed to see
the smallest entry of a row, and $N^{R_N}=e^{R_N\log N}$.
Theorem~\ref{main:A} says that this naive accounting is correct to
within a constant in the exponent, and that no adaptive choice of
roots, orders and times does better. In particular the cost is
subexponential but superpolynomial in $N$, in contrast with the
polynomial costs when samples can be read.

\subsection{Relation to earlier work}
\paragraph{The companion paper}
The paper \cite{Luo27} studies exact coincidence probabilities. It
proves that equal row power sums through order $r$ determine the
smallest entry of a row up to $C\log^2(2N)/r^3$
\cite[Theorem~3.1]{Luo27}, that this is sharp
\cite[Theorem~6.1]{Luo27}, and that when every coincidence
probability is known up to a deterministic additive error the
critical precision is $\exp[-\Theta(H_N)]$
\cite[Theorem~11.1]{Luo27}. Given those results the exponent $H_N$
in Theorem~\ref{main:A} is the natural guess, and its upper bound is
a direct consequence of the endpoint estimate together with a
concentration inequality. What is new here is the statistical
statement and its lower bound: a single pair of chains that defeats
every adaptive randomized strategy at every prescribed time, with
the cost measured in three ways and with the dependence on the
error probability. The pair of \cite[Theorem~6.1]{Luo27} already has
different separation at time one while matching these
probabilities. Here we need more: minimum densities that stay apart
at an arbitrary prescribed time, a spectrum that is disclosed and
identical, and a form that survives a change of the stationary law.
The pair of Theorem~\ref{main:B} is built from two orthogonal
projections for this purpose, and every power of it is given by one
explicit formula.
Theorem~\ref{main:D} has no counterpart in \cite{Luo27}.

\paragraph{Testing with collisions}
Collision counts give sample-optimal tests of uniformity and of
closeness of distributions \cite{Paninski,DGPP}, a test of whether
a Markov chain is close to stationarity after a given number of
steps \cite[Section~4]{BFRSW}, and the expansion test of
\cite{GR}. In these works the samples themselves are available;
collisions are a statistic that the tester chooses to compute, and
the number of samples is polynomial, typically sublinear, in $N$.
In our model the only access to the chain is through the
coincidence of copies that the observer has launched from one state,
and the cost becomes $e^{\Theta(H_N)}$. The comparison shows how
much of the efficiency of collision-based testing comes from being
able to compare samples that were not drawn for the same trial.

\paragraph{Estimating mixing from observations of the chain}
The relaxation time and the mixing time of an ergodic chain can be
estimated from one trajectory of length polynomial in the relevant
parameters \cite{HKLPSW,WK}. Deciding whether a chain given by a
succinct description is close to stationarity at a given time is
computationally hard \cite{BBM}; that is a statement about
computation, whereas ours is about information, and we allow
unlimited computation.

\paragraph{Limited observations}
The closest general framework is inference under information
constraints \cite{ACT}, in which each sample is seen only through a
channel of limited capacity, for instance a single bit, and the
question is how many samples are needed. Our observer also receives
one bit per trial, but the bit is the equality predicate of several
unseen samples and not a function of one sample, and the object
tested is a transition matrix at a time of the observer's choosing.
We are not aware of earlier work on testing Markov chains under an
observation model of this kind, and we did not find any in the
literature searched for this paper.

\paragraph{Moment matching}
Lower bounds obtained from two objects whose low moments agree,
with Chebyshev polynomials supplying the matching upper bounds, are
standard in the estimation of symmetric functionals of
distributions \cite{WY}, and the problem of locating an extreme
element of a list from its power sums is studied in \cite{AOSS}.
The difficulty specific to our setting is that the two objects must
be Markov chains whose rows match at every state and at all times
simultaneously, with nonnegative entries. This is the purpose of the
projection construction.

\paragraph{Sequential design of experiments}
Since Chernoff \cite{Chernoff} it has been understood that the cost
of a sequential experiment with a choice of actions is governed by
an information quantity optimized over the actions; see
\cite{NAV,NJ} for controlled sensing and active sequential
hypothesis testing. Those results concern a fixed finite family of
hypotheses and the limit of small error. Theorem~\ref{main:D} is of
the same type but in a different regime: the hypotheses are
composite and grow with $N$, the error probability is arbitrary in
$(0,1/4]$, only the leading logarithm of the cost is determined, and
the relevant information is the squared Hellinger distance of a
single trial against the least favorable pair.

\subsection{Ideas of the proofs}
The upper bound of Theorem~\ref{main:A} estimates the row power
sums at time $T$ through order $CR_N$ and applies the polynomial
test of \cite{Luo27}: a squared Chebyshev polynomial, multiplied by
a factor that vanishes at the few large entries of a candidate row,
separates a row with a small entry from a row without one. The
coefficients of the test are of size $e^{O(H_N)}$, which is the
source of the cost.

The lower bound needs two chains that no trial can tell apart
unless it is repeated $e^{cH_N}$ times. Matching the coincidence
probabilities exactly through order $c_0R_N$ makes trials of low
order useless, and trials of higher order have success
probabilities so small that their laws under the two chains are
within $e^{-cH_N}$ in relative entropy. For chains of the form
$(1-a)I+a\Pi+(a/\tau)E$ with $E$ an orthogonal projection, every
power is an affine function of $E$, so that matching at all times
reduces to a statement about the rows of two projections: equal
diagonals and equal row power sums, with different smallest entries.
The construction of such projections is the technical core of the
paper and is outlined at the end of Section~\ref{sec:model}. The
chain rule for relative entropy then extends the bound from single
trials to adaptive strategies with random stopping.

For Theorem~\ref{main:C} the same pair is built on a larger uniform
space and compressed to $N$ states by a Markov projection that
keeps the entries that differ between the two chains on
singletons, or, for very small
$\alpha$, replaced by a pair with two groups of rare states.

\subsection{Formal verification and the use of AI}
All four theorems have been formalized and proved in Lean~4 with
Mathlib. Section~\ref{sec:formal} lists the formal statements, the
ways in which they differ from the text, and the parts of the paper
that are not formalized. The sources accompany this paper.

This work was produced with extensive use of artificial-intelligence
systems. A statement is given before the references. The paper has
not yet been reviewed by experts, and the search for prior work
reported above, carried out on 31 December 2026, was not exhaustive.

\subsection{Organization}
Section~\ref{sec:model} defines the model and states
Theorems~\ref{th:cost} and~\ref{th:exact}.
Sections~\ref{sec:inverse} to~\ref{sec:project} construct the two
projections, Section~\ref{sec:chains} derives the chains and the
lower bound, and Section~\ref{sec:upper} proves the upper bound.
Section~\ref{sec:mass} treats unknown stationary laws.
Section~\ref{sec:variational} states the variational
characterization and outlines its proof.
Section~\ref{sec:formal} describes the formalization and
Section~\ref{sec:open} lists open problems. An appendix proves a
lemma on lists with equal power sums that is used in
Section~\ref{sec:mass}.

\section{The model and the main theorems}
\label{sec:model}

\subsection{Chains}
Throughout, $P$ is an irreducible symmetric stochastic matrix on a
set of $N$ states, which we call \emph{names}, with $P(x,x)\ge1/2$
for every $x$. We call such a matrix a \emph{chain}. Its stationary
law is uniform and its eigenvalues are nonnegative. Write
\[
          m_P(t)=N\min_{x,y}P^t(x,y)
\]
for the \emph{minimum density} at time $t$, so that the separation
distance from stationarity at time $t$ is $1-m_P(t)$.
Section~\ref{sec:mass} treats reversible chains with a general
stationary law.

\subsection{Trials}
A \emph{trial} $a=(x;t_1,\ldots,t_j)$ consists of a root $x$, an
order $j\ge1$ and nonnegative integer times $t_1,\ldots,t_j$. In a
trial, $j$ independent copies of the chain are started at $x$ and
run for the times $t_1,\ldots,t_j$ respectively, and the observer
is told one bit: whether all $j$ endpoints coincide. The bit is one
with probability
\[
       M_x(P;\mathbf t)=\sum_y\prod_{i=1}^jP^{t_i}(x,y),
       \qquad \mathbf t=(t_1,\ldots,t_j).
\]
No endpoint, intermediate position or partial match is revealed. All
walks are fresh, within and between trials. With all times equal to
$t$ the success probability is the $j$th power sum of the row
$P^t(x,\cdot)$.

\subsection{Strategies and cost}
The observer knows $N$ and a target time $T\ge1$, which need not
appear in any trial. A \emph{strategy} chooses trials one at a time,
each choice depending on the bits seen so far and on private
randomness, stops at a time that may depend on the same
information, and then outputs a decision. Computation is free. A
strategy has \emph{error at most $\delta$} on a class of chains if,
for every chain in the class, it stops and decides correctly with
probability at least $1-\delta$.

We consider three ways of charging a trial $a=(x;\mathbf t)$:
\[
       c_T(a)=1,\qquad c_T(a)=j,\qquad
       c_T(a)=\frac1T\sum_{i=1}^jt_i ,
\]
that is, by bits, by walks, or by transitions measured in units of
the target time. For each of them the cost of a run is the sum of
the costs of its trials. We use two notions of the cost of a
strategy on a class: the largest expected cost over the class, and
a \emph{hard cap}, a number that the cost of every run never
exceeds. The \emph{minimax cost} $\mathcal C=\mathcal C_T(\delta)$
is the infimum of the cost over strategies with error at most
$\delta$, for the notion and the charging rule under consideration.
A hard cap bounds the expected cost, so upper bounds are strongest
for hard caps and lower bounds are strongest for expected cost.

\subsection{The sharp order of the cost}
Put
\[
              R_N=(N\log^2(2N))^{1/3},\qquad
                        H_N=R_N\log(2N).
\]

\begin{theorem}\label{th:cost}
For all sufficiently large $N$ and every integer
$T\ge1$, consider the problem of deciding between
\[
                   m_P(T)\le1/96
                   \qquad\text{and}\qquad
                   m_P(T)\ge1/24
\]
for chains $P$ on $N$ names. For every $0<\delta\le1/4$ the minimax
cost at error $\delta$ satisfies
\[
           e^{cH_N}\log(1/\delta)
                  \le \mathcal C_T(\delta)\le
           e^{C H_N}\log(1/\delta)
\]
with absolute constants $c,C>0$, for each of the three charging
rules and for both expected cost and hard caps. The lower bound
holds even for a disclosed pair of chains with three distinct
eigenvalues and identical return probabilities at every
time. The upper bound is attained by a strategy that uses only
trials with all times equal to $T$ and order at most $C R_N$.
\end{theorem}

\begin{theorem}\label{th:exact}
The pair in Theorem~\ref{th:cost} can be chosen so that all
mixed coincidence probabilities $M_x(\,\cdot\,;\mathbf t)$ of order
at most $\lfloor c_0 R_N\rfloor$ agree exactly, at all roots and for
all lists of integer times. There is a partition of the names into
two nonempty sets on each of which the entire principal block of
every power agrees. The pair has the form $P_\pm=(1-1/T)I+K_\pm/T$ for one pair of
kernels $K_\pm$ that does not depend on $T$. We call $K_\pm$ the
\emph{active kernels}; the same active kernels serve every target
time.
\end{theorem}

In particular the logarithm of the cost, after division
by $\log(1/\delta)$, has the same order $H_N$ at every
prescribed time. The constants are not optimized. These are finite
testing statements. The hard pair has a bounded ratio of mixing and
relaxation times and is not used to assert a cutoff phenomenon.

\subsection{Outline of the construction}
For an orthogonal projection $E$ killing constants, the
off-diagonal entries of all powers of
$\lambda I+(1-\lambda)\Pi+\mu E$ are affine in the
same entries of $E$, where $\Pi$ is uniform refresh.
It is therefore enough to construct two projections $E_\pm$ with
equal diagonals whose rows have equal power sums through the
required order, while their smallest entries differ. The
difficulty is keeping every entry of $E$ above a
small negative threshold. We use two clusters with
larger positive entries within clusters, and insert
the gap between the two minima in a much smaller cross table.
An initial balance through logarithmically many powers
makes the remaining contribution of the cross table tiny in a
suitable Chebyshev basis. A correction among the larger entries
restores every row identity. The correction must
be symmetric and must kill three directions so that it can
be realized inside a projection.
Section~\ref{sec:inverse} establishes a
polynomially bounded inverse despite these constraints,
using three copies of a grid with different slopes.
Section~\ref{sec:correction} constructs the corrected tables,
Section~\ref{sec:project} completes them to projections, using
paired auxiliary groups with sign symmetry in their individual
columns, and Section~\ref{sec:chains} derives the chains and the
lower bound. Section~\ref{sec:upper} proves the upper bound.

\section{A polynomially bounded inverse for simultaneous row sums}
\label{sec:inverse}
Fix a large integer $r$ and put
$\varepsilon=r^{-20}$. Use a list of labels $i$ with
two attributes $a_i,s_i$; we call $s_i$ the \emph{slope} of the
label. The basic labels form the
grid
\[
       x_j=\tfrac12(1+\cos(\pi(j-1/2)/r)),\qquad
        (a_i,s_i)=(x_j,s),\quad
        1\le j\le r,\quad s=-1,0,1 .
\]
Up to $r$ further labels, all with $(a_i,s_i)=(1,0)$,
may be appended. Write $n$ for the list length, and
\[
       G_{ij}=a_i a_j(1+\varepsilon s_i s_j),\qquad
       \mathcal L=\operatorname{span}\{\one,a,as\}.
\]
Here $as$ denotes the entrywise product. Let
$\mathcal X$ consist of real symmetric $n$ by $n$
matrices annihilating $\mathcal L$, with Frobenius norm.
For $2\le l<r$ let $F_l$ be the polynomial
$T_l(2Y-1)$ with its constant and linear Taylor terms
at zero removed. These form a basis for degree at most
$r-1$ with zero constant and linear coefficients.

\begin{lemma}\label{lem:linear}
The linear map $\mathcal A:\mathcal X\to
\mathbb R^{n(r-2)}$ defined by
\[
        (\mathcal A X)_{il}=\sum_j X_{ij}
                             F_l(G_{ij}/a_i)
\]
has a linear right inverse of norm at most $r^{75}$
for all sufficiently large $r$, using Euclidean norm
in the range. The bound is uniform in the appended
labels.
\end{lemma}

\paragraph{Polynomial estimates used in the proof.}
Throughout this section take uniform norms on the unit
interval or square, with real arguments. A polynomial
of degree at most $r$ has derivative bounded by $C r^3$
times its norm. Indeed expand in $T_l(2Y-1)$ with
coefficients bounded by twice the norm by cosine
orthogonality, and use
$\sup_{[-1,1]}|T_l'|\le l^2$ from the sine formula.
This applies separately in each variable and may be
iterated. Enlarging $[0,1]$ to
$[-2\varepsilon,1+2\varepsilon]$ costs a factor
at most two by the Taylor expansion. For degree
less than $r$, interpolation from the nodes $x_j$
has uniform norm at most $2r$ from maximum norm
on the samples: use the discrete cosine expansion
on the midpoint grid, whose coefficients are bounded
by twice that maximum. Its orthogonality follows by
summing cosines of integer multiples of the midpoint
angles through frequency $2r-2$. In two variables
the cost is at most $4r^2$.

\paragraph{The adjoint modulo the constraints.}
For each label take a polynomial $p_i$ in the indicated
basis. Suppose for real numbers $U_i,V_i,W_i$ and
some $e\ge0$ one has for all labels
\begin{align}
  \big|p_i(a_j(1+\varepsilon s_i s_j))
    +p_j(a_i(1+\varepsilon s_i s_j))
   &- U_i - V_i a_j-W_i a_j s_j \notag\\
   &- U_j - V_j a_i-W_j a_i s_i\big|\le e .
                                                  \label{eq:adj}
\end{align}
We prove
\begin{equation}\label{eq:adj-est}
                     \max_i\|p_i\|\le r^{70} e .
\end{equation}

For each $s\in\{-1,0,1\}$ interpolate the polynomials
on the basic labels of slope $s$ in their first
coordinate to obtain $p_s(X,Y)$ with degree less
than $r$ in each variable. Its Taylor terms of order
zero and one in $Y$ vanish. Define $U_s,V_s,W_s$
by the same interpolation. For every pair $s,t$ the
following polynomial has norm at most $4r^2 e$:
\begin{align*}
 p_s(X,hY)+p_t(Y,hX)
    &-U_s(X)-Y(V_s(X)+t W_s(X))\\
    &-U_t(Y)-X(V_t(Y)+s W_t(Y)),\qquad
                                      h=1+\varepsilon st .
\end{align*}
This is exact tensor interpolation of the residual
in \eqref{eq:adj}. Substitution of $hX,hY$ leaves
the degrees within the grid limits.

Write
\[
            p_s(X,Y)=A_s(Y)+X B_s(Y)+R_s(X,Y)
\]
by splitting off the first two Taylor terms in $X$.
Each of $A_s,B_s$ has zero Taylor terms of order
zero and one. All monomials of $R_s$ have degree
at least two in each variable. Projection onto any
of the three Taylor parts in one variable has norm
at most $C r^3$. Applying the projections in both
variables and setting $E=r^{10}e$ gives
\begin{align}
 \|R_s(X,hY)+R_t(Y,hX)\|&\le E,\label{eq:high}\\
 \|A_s(hY)-u_t(Y)\|&\le E,\label{eq:low1}\\
 \|B_s(hY)-v_t(Y)-s w_t(Y)\|&\le E.\label{eq:low2}
\end{align}
Here $u_t,v_t,w_t$ are the Taylor remainders of
$U_t,V_t,W_t$ in $Y$. The first estimate projects
both variables onto the remainder and the next two
use the constant or linear part in $X$ and remainder
in $Y$. These estimates hold simultaneously for
all nine pairs.

\paragraph{The two high degrees.}
Set $R=R_0$. Taking $t=0$ in \eqref{eq:high}
shows $\|R_s-R\|\le2E$ and
$\|R(X,Y)+R(Y,X)\|\le E$. Taking $s=t=1$ then
using the same antisymmetry at arguments enlarged by
at most $\varepsilon$ gives
\[
       \|R(X,(1+\varepsilon)Y)-R((1+\varepsilon)X,Y)\|
                                                      \le C E.
\]
Taylor's formula gives for $\mathcal D=Y\partial_Y-X\partial_X$
\[
            \|\mathcal D R\|\le C E/\varepsilon+
                                     C\varepsilon r^6\|R\| .
\]
If $R$ is nonzero, at a point attaining its norm
both coordinates are at least $c r^{-3}$, by the
derivative bound and vanishing at the axes. Integrate
along $(e^{-u}X,e^uY)$ from that point to
$(\sqrt{XY},\sqrt{XY})$. The signed interval has
length at most $C\log r$, and the whole arc lies
in the unit square. On the diagonal $|R|\le E/2$.
Consequently
\[
     \|R\|\le E/2+C\log r\|\mathcal D R\|
             \le C'(\log r)E/\varepsilon
\]
after absorbing the small multiple of $\|R\|$.
This bounds all the $R_s$.

\paragraph{The low degrees.}
Taking $t=0$ in \eqref{eq:low1}--\eqref{eq:low2},
there exist $A,B,C_*$ with no constant or linear
term such that
\[
             \|A_s-A\|\le E,\qquad
             \|B_s-B-sC_*\|\le E .
\]
Taking $t=1$ in \eqref{eq:low1} and comparing $s=0,1$
gives $\|A((1+\varepsilon)Y)-A(Y)\|\le C E$.
In \eqref{eq:low2} with $t=1$ take the second
difference in $s=-1,0,1$. Then do the same with
$t=-1$. The two estimates give by addition and
subtraction, with $Y_\pm=(1\pm\varepsilon)Y$,
\[
 \|B(Y_+)+B(Y_-)-2B(Y)\|\le C E,\qquad
 \|C_*(Y_+)-C_*(Y_-)\|\le C E.
\]
Here the errors $O(E)$ remain of that size on
enlarging the interval by the derivative estimates.

For a degree-$r$ or lower polynomial $f$ vanishing
through order one at zero,
\[
     \|Y^j f^{(j)}\|\ge c r^{-3j}\|f\|,
                                          \qquad j=1,2.
\]
Indeed start at a maximum of $|f^{(j)}|$, moving to
$Y=c_0 r^{-3}$ if nearer the origin, retaining at
least half the maximum by the derivative estimate.
Also $\|f^{(j)}\|\ge\|f\|$ by integration. Applying
this bound to the first and second differences above
gives
\[
  \|A\|+\|C_*\|\le C r^3 E/\varepsilon,\qquad
              \|B\|\le C r^6 E/\varepsilon^2.
\]
The first-order Taylor errors before division cost
at most $C\varepsilon^2 r^6$ times the polynomial
norm, and the second-order error costs at most
$C\varepsilon^3 r^9$ times the norm. Both are
absorbed since $\varepsilon r^{15}\to0$.
This proves \eqref{eq:adj-est} with room to spare
for all basic labels.

For an appended label $i$, compare its residual against
a slope-zero grid label with the corresponding
interpolated residual at $X=1$, $s=t=0$.
The term from the other label cancels exactly, as
does its affine contribution. Thus
$p_i(Y)-p_0(1,Y)$ agrees with an affine function
up to $O(r^2e)$ at the nodes $x_j$, and hence up
to $O(r^3e)$ on the whole interval. Projecting away
the affine terms costs at most $C r^3$ again.
This proves \eqref{eq:adj-est} for every label.

\begin{proof}[Proof of Lemma~\ref{lem:linear}]
Given a coefficient vector $u=(u_{il})$ in the
range take $p_i=\sum_l u_{il} F_l$ and let $M$
be the symmetric sum in the first two terms of
\eqref{eq:adj}. If $\Pi$ is orthogonal projection
onto $\mathcal L^\perp$, the adjoint of $\mathcal A$
has value $\Pi M\Pi/2$ at $u$. The difference
$M-\Pi M\Pi$ is a sum of a matrix with rows in
$\mathcal L$ and its transpose, by expanding
about $I-\Pi$. Hence \eqref{eq:adj} holds with
$e=2\|\mathcal A^*u\|_{\rm F}$. The coefficients
$u_{il}$ are precisely the higher Chebyshev
coefficients, so $\|u\|_2\le C r\max_i\|p_i\|$.
This proves a lower singular bound at least
$r^{-75}$ for the adjoint and the asserted right
inverse by elementary linear algebra.
\end{proof}

\section{From weak entries to a small table correction}
\label{sec:correction}
\subsection{A list balanced through logarithmic order}
Let $l=\lfloor(\log r)/100\rfloor$.
There is a list $v$ of length $d\le r^{1/4}$
with entries in $[-1/4,1]$, maximum one, and
\begin{equation}\label{eq:odd}
                   \sum_i v_i^j=0\qquad
                      (1\le j\le l,\ j\text{ odd}).
\end{equation}
We give the short moving-node argument.
Take the $l$ roots $z_i$ of $T_l(2z-1)$, each
repeated $m=\lceil e^{10l}\rceil$ times, and
one extra node at one. Move the latter to $1+s$,
$0\le s\le3$, and move the other nodes by
\[
 y_i(0)=z_i,\qquad
 y_i'(s)=-\frac1m\prod_{j\ne i}
                         \frac{1+s-y_j(s)}{y_i(s)-y_j(s)}.
\]
The first $l$ power sums are unchanged by
differentiation and Lagrange interpolation.
The initial separation and distances to both endpoints
are at least $c/l^2$ by the sine difference formula.
While all motions are within a quarter of this
lower bound the denominator products retain at least
a factor $2^{-l}$ of their original absolute sizes.
The original sizes are at least $l/4^l$ by
differentiating the monic polynomial
$2^{1-2l}T_l(2z-1)$ at its roots.
Numerators are at most $4^{l-1}$ in absolute value.
Thus all speeds are at most $32^l/m=o(l^{-2})$,
so the smooth solution continues to $s=3$.
Concatenate the final list and the negative of
the original, divided throughout by four. This
gives \eqref{eq:odd} and length
$2(1+lm)\le r^{1/4}$ for large $r$.

Append these $d$ labels to the basic grid of
Lemma~\ref{lem:linear}, all with $(a_i,s_i)=(1,0)$.
Write $v$ also for the vector on the full $n$ labels,
zero at the basic grid labels. In particular
$v\perp\mathcal L$.

\subsection{A simultaneous exact identity}
\begin{lemma}\label{lem:correction}
There is an absolute $c_*>0$ such that whenever
\[
               0<z\le c_*\log^2 r/r^2 ,
\]
there is an $X\in\mathcal X$ with
$\|X\|_{\rm F}\le r^{-200}$ for which the two
concatenated row lists
\[
 \big((G_{ij}+X_{ij})_j,\ ( z v_i v_j)_j\big),
       \qquad
 \big((G_{ij}-X_{ij})_j,\ (-z v_i v_j)_j\big)
\]
have identical power sums through degree $r$,
for each $i$. By symmetry this also holds for columns.
\end{lemma}
\begin{proof}
For a polynomial $p$ of degree at most $r-1$ let $H_p$
be its primitive with zero constant term. Put
\[
  D_i(X;p)=\frac{a_i}2\sum_j
        \left[H_p((G_{ij}+X_{ij})/a_i)
                   -H_p((G_{ij}-X_{ij})/a_i)\right].
\]
Define $b_i(p)$ by the same formula replacing $G$ by
zero and $X_{ij}$ by $z v_i v_j$. We need
$D_i(X;p)+b_i(p)=0$ for all $i,p$, since choosing a
monomial for $p$ gives the corresponding power-sum
identity one degree higher after rescaling.
For $p=1$ both terms vanish by the row constraints
and \eqref{eq:odd}. For $p=Y$ the second term
vanishes by evenness of the primitive, and the first
is a multiple of
$\sum_j X_{ij}a_j(1+\varepsilon s_i s_j)=0$.
It remains to impose the identities for $p=F_j$
from Lemma~\ref{lem:linear}.

\paragraph{Size of the discrepancy before correction.}
We claim that the Euclidean norm of the vector
$b=(b_i(F_j))_{i,j}$ is at most $r^{-400}$.
It vanishes unless $a_i=1$ and $i$ is an appended
label. In that case the Taylor coefficients of the
primitive at degrees at most $l$ contribute zero,
by \eqref{eq:odd} and cancellation of even powers.
For $k\ge2$ the magnitude of the coefficient of
$Y^k$ in $F_j$ is at most
\[
                       (C r^2/k^2)^k .
\]
Indeed the shifted Chebyshev polynomial has at
order $k$ absolute Taylor coefficient
\[
       \frac{2^k}{k!}
         \prod_{h=0}^{k-1}\frac{j^2-h^2}{2h+1}
                      \le \frac{4^k r^{2k}}{(2k)!}
\]
for $k\le j$, and zero thereafter. The formula follows
by differentiating the Chebyshev differential equation
$(1-X^2)T_j''-XT_j'+j^2T_j=0$ repeatedly at one
and using parity. For $k\ge l$ the bound at $|Y|\le z$
is at most $(C' c_*)^k$. Take $c_*$ sufficiently small
that the geometric tail is at most $r^{-410}$.
Integration to form the primitive only introduces
the extra factor $z/(k+1)$ termwise. Summing over
labels and accounting for the dimension proves
the claim.

\paragraph{Correction by contraction.}
Write $\mathcal F(X)$ for the vector of $D_i(X;F_j)$.
Its derivative at zero is exactly $\mathcal A$.
On the ball $\|X\|_{\rm F}\le r^{-200}$ the derivative
satisfies
\[
            \|\mathcal F'(X)-\mathcal A\|_{\rm op}
                                       \le r^{25}\|X\|_{\rm F}.
\]
Indeed $a_i\ge c/r^2$ and
$G_{ij}/a_i\in[0,1+\varepsilon]$. All perturbed
arguments stay in $[-2\varepsilon,1+2\varepsilon]$.
The uniform derivative bound of Section~\ref{sec:inverse} gives
$\sup |F_j'|\le C r^3$ there, also accounting for
subtraction of the linear term. Each derivative
coefficient thus changes by at most
$C r^5\|X\|_{\rm F}$, and the number of rows and
columns of the derivative is $O(r^2)$ each.
This implies the displayed bound with room.

Let $\mathcal B$ be the right inverse of
Lemma~\ref{lem:linear}. On that ball use
\[
        X\longmapsto -\mathcal B\big(
                 b+\mathcal F(X)-\mathcal A X\big).
\]
Its value at zero has norm at most $r^{-325}$
and its Lipschitz constant is at most $r^{-100}$.
It maps the closed ball into itself and has a fixed
point. Applying $\mathcal A$ at this point gives
$\mathcal F(X)+b=0$, completing the proof.
\end{proof}

\section{The orthogonal projections}
\label{sec:project}
We now construct two orthogonal projections $E_+,E_-$
on $N$ coordinates annihilating $\one$. Put
\[
       \tau=10^6,\qquad
       r=\lfloor c_0 (N\log^2(2N))^{1/3}\rfloor
\]
for a sufficiently small fixed absolute $c_0>0$.
All asymptotics are as $N$ tends to infinity for this
fixed choice. In particular $N=r^{3+o(1)}$.
The target properties are common diagonals and identical
row power sums through $r$, together with the bounds
\begin{equation}\label{eq:projection-bound}
      \min_{i,j}(E_-)_{ij}=-\tau/N,\qquad
      \min_{i,j}(E_+)_{ij}\ge-\tau/(2N).
\end{equation}

\subsection{Coordinates and the common high table}
Take four groups $U_1,U_2,V_1,V_2$, called main groups.
Each uses a copy of the $n$ labels of Section~\ref{sec:correction} plus
five additional coordinates $d_0,d_1,d_2,d_3,d_4$
with respective attributes
\[
       (1,0),\quad(1,0),\quad(1/2,0),\quad(1,1),\quad(1,-1).
\]
Extend $v$ by zeros on them. Write $a$ and $as$ also
for the extended vectors. The sums of $as$ and $a^2s$
are zero. A cluster $g=1,2$ consists of $U_g$ and
$V_g$. Take these auxiliary sets, disjoint from all
main coordinates and from one another:
\begin{itemize}
\item For each cluster, a set $Z_g$ of size
$M_0=\lfloor N/16\rfloor$ and a set $Y_g$ of size
$M_1=2\lfloor N/64\rfloor$.
\item Four further sets of size $M_1$, and $2n$ further
sets of size two. Call these the direction sets,
of respective sizes $m_l$. Each is divided into two
halves. Let $M=\sum_l m_l$ be the size of their union.
\end{itemize}
The total count is less than $N$ for large $N$.
Unused coordinates are zero on all vectors used to
construct the projections.

For either cluster let $S=2\sum_i a_i$ and set
\[
              A^2=2\sum_i a_i^2+S^2/M_0,\qquad
              \lambda=1/A^2 .
\]
The sums here include the five additional coordinates.
Each cluster supplies two unit columns as follows,
with all unspecified entries zero.
\begin{itemize}
\item The first column equals $a/A$ on both main
groups in that cluster and $-S/(M_0 A)$ on $Z_g$.
\item The second equals $\sqrt\varepsilon\,as/A$
on both main groups in the cluster. Complete its
norm to one on $Y_g$ by opposite equal-magnitude
entries on two balanced halves.
\end{itemize}
These four columns are orthonormal and have zero sums,
using the two cancellations involving $s$. In particular
the needed contribution to the squared norm on $Y_g$
is positive since $\varepsilon<1$.
On $U_g,V_g$ the projection onto them has cross table
$\lambda G$ (using the same formula also for the five
extra coordinates). Between clusters the table is zero.
We call these four columns the \emph{high columns} and $\lambda G$
the \emph{high table}; they are common to the two projections.
Here $A^2\asymp r$, since the basic grid has a positive
fraction of its $a_i$ bounded away from zero.

We can apply Lemma~\ref{lem:correction} at
\[
                          z=\frac{\tau}{N\lambda}.
\]
Indeed $r^3/(N\log^2 r)\le C c_0^3$ for all large $N$,
so $z\le c_*\log^2 r/r^2$ by choosing $c_0$ small.
Use the resulting $X$ padded by zero rows and columns
on the five extra coordinates. The desired cross change
between $U=U_1\cup U_2$ and $V=V_1\cup V_2$ is
a signed copy of
\begin{equation}\label{eq:Z}
   Z=\begin{pmatrix}
         \lambda X&(\tau/N)vv^{\T}\\
         (\tau/N)vv^{\T}&\lambda X
      \end{pmatrix}.
\end{equation}
We will add a projection contributing $\pm Z$ on
this block, with no changes inside either principal
main side and with exact row comparisons on the new
points.

\subsection{Factoring the small table}
Use matrices $B,J$ with rows in $U,V$ respectively,
one column per direction set. We require
\[
                        B J^{\T}= Z .
\]
Every column must sum to zero and be orthogonal
to $a,as$ separately in each of its main groups.
We also require the list of entries of every column
of $J$ to be invariant as a multiset under negation.

First split $v=v^{(1)}+v^{(2)}$ into two such
sign-symmetric lists of entries of modulus at most one,
supported only on the $d$ appended labels.
Indeed order those entries to keep every partial sum
between $-1$ and $1$ by always choosing a remaining
entry of the opposite sign from the current sum if
nonzero. Call the partial sums $S_i$. Then
$v=\sum_{i<d} S_i(\mathbf e_i-\mathbf e_{i+1})$
in this order. Use odd indices $i$ for one list
and even for the other. The paired differences in
each list are disjoint. Each has zero sum, and the
attributes on their support are $(1,0)$.
For $g=1,2$ and $l=1,2$ take one of the four large
directions with
\[
  B_{\cdot,(g,l)}=\sqrt{\tau/N}\ v\text{ on }U_g,\qquad
  J_{\cdot,(g,l)}=\sqrt{\tau/N}\ v^{(l)}
                                       \text{ on }V_{3-g}.
\]
Use zeros elsewhere. These give exactly the off-diagonal
blocks of \eqref{eq:Z}.

For each $g$ and $i\le n$ take a small direction.
In $V_g$ form
\begin{align*}
 h_i={}&\mathbf e_i-\mathbf e_{d_0}
        -2(a_i-1)(\mathbf e_{d_1}-\mathbf e_{d_2})\\
       &\hspace{18mm}
        -(a_i s_i/2)(\mathbf e_{d_3}-\mathbf e_{d_4}).
\end{align*}
It consists of three disjoint pairs of opposite entries,
has bounded norm, and is orthogonal to $\one,a,as$.
Use the columns
\[
        J_{\cdot,i}=r^{-20}h_i\text{ on }V_g,\qquad
        B_{\cdot,i}=r^{20}\lambda X_{\cdot i}\text{ on }U_g
\]
with group index implicit. The five extra coordinates
of $B J^{\T}$ in this sum vanish because
$X\one=Xa=X(as)=0$. This gives $\lambda X$ on
the intended block. The column requirements on $B$
hold by symmetry of $X$.

\subsection{Completing to a projection}
Let $F$ have as its columns the unit contrasts of
the direction sets, each taking values
$\pm 1/\sqrt{m_l}$ on its two halves, zero off its
own set. In particular $F^{\T} F=I$.
We use a positive definite matrix $H$ with
\begin{equation}\label{eq:H}
              H(I+B^{\T}B)H-H+J^{\T}J=0,\qquad
              H=I-B^{\T}B-J^{\T}J+O(\zeta^2),
\end{equation}
in operator norm, where $\zeta=\|B\|_{\rm F}^2+
\|J\|_{\rm F}^2=O(d/N)=o(1)$. The last estimate
uses the four large columns and the bounds
$O(r^{-20})$ and $O(r^{-180})$ on the norms of
individual small columns of $J,B$.
For existence put $H=I+L$ and solve
\[
           L=-L^2-(I+L)B^{\T}B(I+L)-J^{\T}J .
\]
The right side maps the closed symmetric operator
ball of radius $2\zeta$ into itself for small $\zeta$
and has Lipschitz constant $O(\zeta)$. Its fixed point
satisfies \eqref{eq:H}. Put $D=H^{1/2}$.

Use the columns of the following matrix on the three
indicated sets, zero elsewhere:
\[
      \begin{array}{c|c}
                U&B D\\
                V&\pm J D^{-1}\\
           \text{direction sets}&F D .
      \end{array}
\]
Their Gram matrix is $I$, since multiplying it on
both sides by $D$ gives
$H B^{\T}B H+J^{\T}J+H^2=H$ by \eqref{eq:H}.
They are orthogonal to the four common high columns
and to constants by the column requirements.
Finally add the common orthogonal projection onto
functions supported on the direction sets, constant
on each such set and of total sum zero. This space
is orthogonal to every earlier column. The resulting
sum of projections is $E_\pm$.

On the three indicated sets the new column projection
alone has blocks
\begin{equation}\label{eq:projblock}
 \begin{pmatrix}
  B H B^{\T}&\pm BJ^{\T}&B H F^{\T}\\
  \pm J B^{\T}&J H^{-1} J^{\T}&\pm J F^{\T}\\
  F H B^{\T}&\pm F J^{\T}& F H F^{\T}
 \end{pmatrix}.
\end{equation}
In particular the $U,V$ change is exactly the
prescribed $\pm Z$. The $V$-to-direction change is
exactly $\pm J F^{\T}$, with no mixing of different
direction coordinates.

\subsection{Moments at all starts}
The diagonal is unchanged by \eqref{eq:projblock}.
In a row from $U_g$ the only changed entries are those
ending in $V$. After omitting unchanged extra entries
these lists are exactly the two lists of
Lemma~\ref{lem:correction}, multiplied by $\lambda$,
since $\lambda z=\tau/N$. Rows from $V_g$ have the
same property on $U$ by symmetry. Their changed entries
on the direction sets are merely permuted, by
interchanging the two halves of each set. For any row
from a direction set the changes on $V$ are a multiple
of one column of $J$ replaced by its negative, also a
permutation. All other rows are common. This proves the
required power sums from every root.

\subsection{Entry bounds}
We check \eqref{eq:projection-bound}, keeping track of
negative entries even on the auxiliary sets.

On $U,V$ the two within-cluster tables are
$\lambda(G\pm X)$. All are nonnegative for large $r$,
since $a_i\ge c r^{-2}$ and $\|X\|_{\rm F}\le r^{-200}$.
The two between-cluster tables are
$\pm(\tau/N)vv^{\T}$. For minus the minimum is
$-\tau/N$, and for plus it is at least $-\tau/(4N)$.

Within $U$ the block $B H B^{\T}$ differs from
$B B^{\T}$ by $O(\zeta^2)=o(1/N)$ entrywise, and
the same holds for $J H^{-1}J^{\T}$ and $J J^{\T}$
within $V$. The small columns in these two Gram
matrices contribute $o(1/N)$ even in operator norm.
The large columns have no contributions between
distinct clusters. Within a cluster their entries
have magnitude at most $4\tau/N$, and are supported
only on the appended labels where the common high
projection is $\lambda\asymp1/r$. Elsewhere the
common high contribution within a main group is
nonnegative.

In the main-to-direction blocks we may replace
$BH$ by $B$ with entrywise error at most
$O(\zeta^{3/2})=o(1/N)$, since $d\le r^{1/4}$
and $N=r^{3+o(1)}$. The large directions therefore
give entries of magnitude at most
$\sqrt{\tau/(N M_1)}+o(1/N)\le 7\sqrt\tau/N$.
The small directions cost $o(1/N)$.
Within the direction sets, $F F^{\T}$ plus the
projection onto the zero-sum set constants is
uniform averaging on each half separately minus
the constant matrix $1/M$ on their union.
It has minimum at least $-1/M$. The correction
$F(H-I)F^{\T}$ is $o(1/N)$ entrywise. Indeed the
$O(\zeta^2)$ remainder in \eqref{eq:H} has this
bound, while entries of $B^{\T}B+J^{\T}J$ involving
a small direction are already $o(1/N)$.
Entries between large directions are $O(\zeta)$
but are divided by $M_1$ on both half sets
through the two factors $1/\sqrt{M_1}$.

Finally the first common column in a cluster can
contribute negatively only between that cluster's
main groups and $Z_g$, with magnitude at most
$S/(M_0 A^2)\le 100/N$ for large $N$, by the
grid sums $\sum_{j=1}^r x_j=r/2$ and
$\sum_{j=1}^r x_j^2=3r/8$. The second column has
magnitude at most $1/M_1$ in its projection on
$Y_g$ and mixed entries of magnitude at most
$\sqrt\varepsilon/(A\sqrt{M_1})=o(1/N)$ there.
The remaining points contribute zeros. All these
negative bounds lie strictly inside $\tau/(2N)$,
except for the intended minus table, proving
\eqref{eq:projection-bound}.

\section{Markov chains and all observation times}
\label{sec:chains}
Put $\Pi=\one\one^{\T}/N$ and $a=1/8$, and use the
projections constructed in Section~\ref{sec:project}. From here on
the letter $a$ denotes this constant.
Define
\[
 K_\pm=(1-a)I+a\Pi+(a/\tau)E_\pm,\qquad
 P_\pm=(1-1/T)I+K_\pm/T.
\]
By \eqref{eq:projection-bound} these are nonnegative
symmetric matrices fixing constants and with diagonals
at least $1-a$. They are irreducible since unused
coordinates have strictly positive links to every
other point. Both projections have the same rank
strictly between zero and $N-1$ by construction.
Thus the three eigenvalues of the two $P$ matrices
are $1,\theta=1-a/T$ and $\theta+a/(\tau T)$
with equal multiplicities. We have
\[
 P_\pm^t=\Pi+\theta^t(I-\Pi)
       +\big[(\theta+a/(\tau T))^t-\theta^t\big]E_\pm .
\]
In particular the diagonal is common. The only sign
changes are across the partition into $V$ and its
complement. For each root the multiset of off-diagonal
entries of $E$ has equal power sums through $r$
in the two models, since the diagonal was equal.
Every mixed product at one off-diagonal position is
a polynomial of degree at most its order in that
single entry. This gives Theorem~\ref{th:exact}
including zero times.

For the plus model, each active entry of $K_+$ is at
least $a/(2N)$. Hence
\[
              m_{P_+}(T)\ge1-(1-a/(2T))^T
                                    \ge 1-e^{-a/2}>1/24 .
\]
In the minus model take the pair with $E_-$ entry
$-\tau/N$. The power formula bounds the minimum by
\[
  \begin{aligned}
    &1-(1-a/T)^T-\tau
         \big[(\theta+a/(\tau T))^T-\theta^T\big]\\
       &\hspace{9mm}\le 1-(1-a/T)^T-a(1-a/T)^{T-1}
                                  \le a^2/2<1/96 .
  \end{aligned}
\]
Indeed the middle expression is the probability
of at least two successes in $T$ Bernoulli trials
of parameter $a/T$, bounded by the expected number
of success pairs. The estimate is uniform down to
$T=1$. For both chains the separation distance falls below $1/4$
within $O(T)$ steps, by the same power formula and
\eqref{eq:projection-bound}: the worst deficit is
at most $(1+\tau)(\theta+a/(\tau T))^t$, and
$\tau$ is an absolute constant.

\subsection{A statistical lower bound}
Consider first $K_\pm$ in active time, which means
the preceding formula with $T=1$. All off-diagonal
entries of the projections that can change are
$O(1/r)$ in absolute value. Indeed the $U,V$ entries
are $O(\lambda)=O(1/r)$, with $\lambda=1/A^2$ as in
Section~\ref{sec:project}, and the changing auxiliary
entries there are $O(1/N)$. Therefore for each
such pair of labels all active power entries are at
most $C/r$ by the power formula. For bit means
$p,q$ at any given root and times this gives
\[
                  |p-q|\le2(C/r)^{j-1}
                         \qquad(j>r)
\]
by summing one factor over just the changing destinations.
Through order $r$ the means agree exactly. Also a
zero time forces the root and gives identical answers.

For positive times and $j>r$, both means lie between
$N^{-j}$ and $0.9$. The lower bound uses the common
root endpoint and nonnegative spectrum. For the upper
bound the largest entry of the active matrix is at
most $1-a+a/N+a/\tau<0.9$ for large $N$. No later
power has a larger maximum, and conditioning on one
other endpoint gives the bound. The binary relative
entropy in either direction is thus bounded by
\[
       |p-q|
       \left(\left|\log(p/q)\right|+
                    \left|\log((1-p)/(1-q))\right|\right)
             \le C j\log N\,(C'/r)^{j-1}\le e^{-cH_N}
\]
for large $N$, since $\log r\asymp\log N$.
The first bound is the sum of the two directed
divergences.

For arbitrary $T$ condition on the independent
binomial active counts with step probability $1/T$.
Their laws are identical in the two models. If any
active count vanishes the conditional means agree.
By discarding the counts the binary relative entropy
cannot increase. Hence its bound for one trial is
\[
           e^{-cH_N}\min\left(1,\sum_i t_i/T\right).
\]
This is at most $e^{-cH_N}$ times the cost in each
of the three conventions. For a sequential strategy
the conditional relative entropies add by the chain
rule, including its common random seed. For
unbounded stopping pad after termination and project
the truncated transcript onto the event of deciding
plus by its truncation time. Letting that time tend
to infinity gives the lower bound
$(1-2\delta)\log((1-\delta)/\delta)$ on the expected
sum of the per-trial entropy bounds under plus.
This proves the required lower estimates.

\section{The matching upper bound}
\label{sec:upper}
The upper bound in Theorem~\ref{th:cost} uses repeated-time trials
and a polynomial test in which the large entries of a candidate
row are cancelled by polynomial factors. Let $p,q$ be probability vectors of length $N$
with $\min p=\alpha\le1/(96N)$ and
$\min q=\beta\ge1/(24N)$. Set
$m=\lceil C_0 R_N\rceil$ for a sufficiently large
absolute constant and $u=8/m$. There are at most
$m/8$ entries of $q$ above $u$. The test
\[
       B(X)=\prod_{q_i>u}
                 \left(\frac{q_i-X}{q_i-\alpha}\right)^2
        T_{\lfloor m/4\rfloor}
                \left(1+\frac{2(\beta-X)}{u-\beta}\right)^2
\]
has degree at most $m$, is nonnegative on the real
axis and at most one on $q$. Its absolute coefficient
sum is bounded by $(C m)^m$ by the Chebyshev recurrence,
since $\beta\le1/N=o(u)$ and $\alpha<\beta$.
At $\alpha$ the value is at least
$\tfrac14\exp(c m\sqrt{m/N})>2N$ for the indicated
choice of $C_0$, by the hyperbolic cosine formula.
Thus the sums of $B$ over the two lists differ by
more than $N$, and some power sum through order $m$
differs by at least $d_N=N/(C m)^m$.

For every root and each order from two through $m$
estimate the coincidence probability at repeated
time $T$ to accuracy $d_N/4$. This is the corresponding
power sum of the transition row at $T$. Use
$\lceil C d_N^{-2}\log(2Nm/\delta)\rceil$ independent
trials per choice. By Hoeffding's inequality
and a union bound all estimates are accurate with
probability at least $1-\delta$. Accept the high
hypothesis if every root admits a probability vector
of minimum entry at least $1/(24N)$ fitting its
power sums within $d_N/2$ of the estimates. This is
a compact finite-dimensional feasibility test under
free computation. Accurate estimates force the
correct answer by the preceding gap and by using
the actual rows in the high case. The cost has
the claimed upper bound even after multiplication
by $m$ for walks or normalized transitions.
This proves Theorem~\ref{th:cost}.

\section{Unknown stationary law}
\label{sec:mass}
The letters $\alpha,\beta,U,L,D,g,b$ and $A$ are reused in this
section with the meanings introduced here. The chain is now
irreducible, reversible and half-lazy on $N$ names, and
its stationary law $\pi$ is unknown except
for $\pi_{\min}\ge\alpha$, where $0<\alpha\le1/N$.
A trial returns the bit that independent walks from
one chosen root, run for arbitrary individual times,
all end at the same point. No names of endpoints or
intermediate positions are revealed. Use arbitrary
fresh trials, adaptive choices, random stopping and
free computation. With $m_P(T)=\min_{x,y}P^T(x,y)/\pi_y$
the prescribed promise is
\[
                    m_P(T)\le\eta/4
                   \qquad\text{versus}\qquad
                    m_P(T)\ge\eta .
\]
Set
\[
      D=\log(1/\alpha),\qquad
      R=\min\left\{N,\left(
                    \frac{\log^2(2N)}{\alpha}\right)^{1/3}\right\}.
\]

\begin{theorem}\label{th:fixed}
For each fixed $0<\eta\le1/24$, all sufficiently
large $N$, all $0<\alpha\le1/N$, integer $T\ge1$
and $0<\delta\le1/4$, the minimax cost satisfies
\[
         e^{c_\eta RD}\log(1/\delta)
                    \le\mathcal C\le
         e^{C_\eta RD}\log(1/\delta).
\]
The assertion applies to trial count, walk count and
total transitions divided by $T$, with either worst
expected costs or hard caps. The lower bound permits
disclosure of the pair, including its common stationary
law and all point returns at every time. All orders
through $c_\eta R$ can be exactly indistinguishable
even with unrestricted mixed times.
\end{theorem}
Section~\ref{sec:mass-upper} proves the upper bound by a trace
screening followed by a signed polynomial test. The lower bound
is proved by two constructions. For $\alpha\ge N^{-4}$, where
$D\asymp\log N$, Section~\ref{sec:virtual} compresses a projection
pair on a larger uniform space. For $\alpha<N^{-4}$, where $R=N$,
Section~\ref{sec:rare} uses two groups of rare states.

\subsection{The upper bound}
\label{sec:mass-upper}
Write
\[
   D_\eta=\log\frac1{\eta\alpha},\qquad
   R_\eta=\min\Bigl\{N,\Bigl(\frac{\log^2(2N)}{\eta\alpha}\Bigr)^{1/3}\Bigr\}.
\]
For fixed $\eta$ these are comparable to $D$ and $R$. We prove the
upper bound $e^{CR_\eta D_\eta}\log(1/\delta)$ with an absolute
constant $C$.

\paragraph{A stationary comparison}
Let $L=\lceil 6D_\eta/\eta\rceil$ and $U=LT$. First estimate
$\operatorname{tr}(P^U)-1$ by the $N$ probabilities
$M_x(0,U)$ with total absolute error at most $\alpha/100$.
Reject the high promise if the estimate exceeds
$\alpha/25$. Under the high promise
\[
          P^T=\eta\mathbf1\pi^{\mathsf T}+(1-\eta)R
\]
for a stochastic $R$ preserving $\pi$, so the nonconstant
eigenvalues of $P^T$ are at most $1-\eta$. Therefore
the true excess trace is at most
$Ne^{-6D_\eta}<\alpha/100$ and this rejection is impossible
on successful estimation. Under either promise if the
test passes then $\lambda_2(P)^U\le\alpha/20$, by
nonnegativity of all eigenvalues. Reversibility and
spectral contraction on centred functions give
\[
             |P^U(x,y)/\pi_y-1|
                  \le\lambda_2(P)^U/\sqrt{\pi_x\pi_y}
                  \le1/20 .
\]
Thus the signed row entries
\[
         b_y=P^T(x,y)-(\eta/2)P^U(x,y)
\]
are all at least $g=\eta\alpha/4$ under the high
promise. In the low case some row has an entry below
zero by at least $\eta\alpha/5$. Each row lies in
$[-1,1]^N$ and its total positive mass is at most one.

\paragraph{Testing a signed minimum}
Take
$r=\lceil C_0(\log^2(2N)/(\eta\alpha))^{1/3}\rceil$
for a sufficiently large absolute $C_0$. First suppose
$r<N$. For any candidate high row $b$ and threshold
$u=8/r$, there are at most $r/8$ entries above $u$.
The polynomial
\[
    B(z)=\prod_{b_y>u}\left(\frac{b_y-z}{b_y}\right)^2
               T_{\lfloor r/4\rfloor}
                    \left(1+\frac{2(g-z)}{u-g}\right)^2
\]
uses the Chebyshev polynomial and has degree at most
$r$. It is nonnegative on the real axis, at most one
on the candidate row and at every $z\le0$ has value
at least
$\tfrac14\exp(c r\sqrt{g/u})>2N$ by taking $C_0$
large, since $g/u\le 1/2$. Its absolute coefficient
sum is at most $(C r)^r$ by the Chebyshev recurrence
and submultiplicativity. For $r\ge N$ instead take
$B(z)=\prod_y(b_y-z)^2$. It vanishes on the candidate
row, has coefficient sum at most $4^N$ and is at least
$g^{2N}$ on $z\le0$.

Let $r'=r$ in the first case and $r'=2N$ in the second. In either
case the moment vectors of a high candidate and of a row with a
nonpositive entry differ in some ordinary power sum of degree at
most $r'$.
The difference is at least $\exp(-C_1R_\eta D_\eta)$ for an
absolute $C_1$, by comparing the two sums of $B$.
Every power sum of the signed row is a linear
combination of mixed queries with times $T,U$ at
that same order, using the binomial coefficients
of $(X-\eta Y/2)^j$, with absolute coefficient sum
$(1+\eta/2)^j$. Hence it suffices to estimate all
these probabilities with error $\exp(-C_2R_\eta D_\eta)$
for a larger absolute $C_2$. Accept high precisely
when the trace test is passed and in every row some high candidate
fits the signed
moments to within one third of the separating error.
This finite-dimensional minimum over the compact
set of candidate rows is available under free computation.

Use independent repetitions with Hoeffding's inequality and a union bound over $O(N(1+r'^2))$
queries including the trace. This gives simultaneous
estimation with probability at least $1-\delta$
within $e^{C R_\eta D_\eta}\log(1/\delta)$ trials.
Multipliers $r'$ and $r' U/T$ for the other normalized
costs are absorbed by enlarging $C$, proving the
upper bound.

\subsection{The lower bound for $\alpha\ge N^{-4}$: a virtual uniform pair and its compression}
\label{sec:virtual}
Set $N_*=\lfloor1/\alpha\rfloor$ and
\[
  r=\left\lfloor c_0
      \min\{N,(N_*\log^2(2N))^{1/3}\}\right\rfloor
\]
for sufficiently small absolute $c_0$.
Thus $N\le N_*\le N^4$ and $r\asymp R$.
Use the construction of Sections~\ref{sec:inverse} to~\ref{sec:project}
with virtual size $N_*$ and order $r$. We check that
all estimates remain valid when $r$ is smaller
than the proportional order for $N_*$.
First $\log r\asymp\log N$, $r^3/(N_*\log^2 r)
\le C c_0^3$, so the parameter
$z=\tau/(N_*\lambda)$ of Section~\ref{sec:project} is within
the range of Lemma~\ref{lem:correction}. Here
$\lambda\asymp1/r$ and $\tau=10^6$.
We have $N_*\ge c r^3/\log^2 r$ and $N_*\le C r^4$:
the upper bound follows by splitting according to
the two terms in the minimum. In particular all
uses of the small columns with norms $O(r^{-20})$
and $O(r^{-180})$, and of the slope coefficients
$r^{-10}$, still give $o(1/N_*)$ where needed.
For instance the mixed main and slope completion
term is $O(r^{-10}/\sqrt{rN_*})=o(1/N_*)$.
The large-column squared norm bound
$\zeta=O(d/N_*)$ with $d\le r^{1/4}$ gives
$\zeta^{3/2},\zeta^2=o(1/N_*)$. The count of main
and size-two direction points is $O(r)$, a small
fraction of $N$ for small $c_0$. Hence the two
projections still have all the conclusions of that
construction, with the same bounds $-\tau/N_*$ for
minus and $-\tau/(2N_*)$ for plus.

With $\Pi$ uniform refresh on $N_*$ points use
\[
   K_\pm=(1-a)I+a\Pi+(a/\tau)E_\pm,\qquad
   P_\pm=(1-1/T)I+K_\pm/T,\qquad a=3\eta .
\]
The same power formula gives $m_{P_+}(T)\ge
1-e^{-a/2}>\eta$ and
$m_{P_-}(T)\le a^2/2<\eta/4$ at a pair of main points whose entry
of $E_-$ equals $-\tau/N_*$. The active matrices
are half-lazy, symmetric and irreducible.

\paragraph{Exactly $N$ names}
The main points in $U,V$, the small direction sets,
the sets $Z_g,Y_g$ and the four large direction sets
are as in Section~\ref{sec:project}. The remaining points
are unused in the projections.
Keep every main point and each point of each small
direction set as a singleton.
If $N_*\le2N$, keep all the other used points as
singletons as well. There are fewer than $N$ such
points in total, since the used count is
$(5/16+o(1))N_*$ in this case. Combine the unused
points into balanced classes, of sizes differing by
at most one, to fill exactly $N$ names.
If $N_*>2N$, merge each $Z_g$ to one name, each
$Y_g$ to two names according to its halves and each
large direction set to two names according to its
halves. There are now fewer than $N/2$ used
names for small $c_0$ and all large $N$. The
unused set has more than $N_*/2>N$ points since the
used count is at most $5N_*/16+O(r)$.
Again make balanced classes of unused points to
reach $N$ names.

Every permutation within a class is an automorphism
of each matrix, since the entries of each defining
column of the projections are constant there,
including the basis for the set-constant space.
Thus this is a Markov projection, whose powers are
obtained by summing over the destination class from
any representative. The projected law is class size
divided by $N_*$, giving minimum $1/N_*\ge\alpha$.
Reversibility, half-laziness and irreducibility
persist. The density in each entry is the average
of the old densities over its destination class,
so the high bound is preserved. The low pair is
still a pair of singletons with unchanged density.
All point returns remain common because no within-class
entry changes.

\paragraph{The comparisons at the merged roots}
In every power, a changing main-to-direction entry
from $V$ is paired with the opposite half of the same
direction set. The halves have equal cardinalities,
and are either kept as individual points or each
merged to one, so this is still one permutation
simultaneously at every time. From a direction
point the list on $V$ is also changed only by one
permutation common to all times, by columnwise
sign symmetry of $J$ in Section~\ref{sec:project}. All the $V$ points
are singletons. This argument includes starts on a
merged half, since any representative gives its row.
All other changes are between singleton points of
$U$ and $V$. Their contributions match through
order $r$ as in Section~\ref{sec:project}, by the
two corrected tables. The other entries are common.

In particular the only possible difference of query
means in active time at any order comes from the
$U,V$ tables of singletons with a main root. Those
entries are $O(1/r)$ at all times by the same power
formula. Hence for $j>r$ the discrepancy is at most
$2(C/r)^{j-1}$ by summing one factor. Any positive-time
query with $j>r$ has success probability at least
$N_*^{-j}$, since all endpoints are at the root with at least this
probability. For a main root its
probability is bounded above by $1-c_\eta$.
Indeed every used class has exit probability
at least $a$ times the fraction of unused points.
Each unused class has exit probability $a$ times
the fraction outside that class, and all such
classes have size at most $N_*/2$ for large $N$ by
the balanced choice. Thus all active diagonals are
bounded away from one. Since active off-diagonal
entries are at most $1/2$, the same maximum-entry
bound holds at all positive times, by stochasticity.

As in Section~\ref{sec:chains}, with the bound $1-c_\eta$ just proved in
place of $0.9$, comparison of the two
binary relative entropies gives at most
\[
             C_\eta j \log N_*\,(C/r)^{j-1}
                             \le e^{-c_\eta R D}
\]
for every trial in active time whose success probabilities differ. This
uses $\log N_*\asymp\log r\asymp D$ on the present
range. A zero time in the list gives common response
probabilities. Integrating the independent activity
clocks of rate $1/T$ therefore supplies the additional
factor $\min(1,\sum_i t_i/T)$ in the bound. Chaining
conditional entropies up to stopping and projecting to
the decision proves the lower bound of
Theorem~\ref{th:fixed} for $\alpha\ge N^{-4}$.

\subsection{The lower bound for $\alpha<N^{-4}$: two rare groups with identical stationary law}
\label{sec:rare}
The construction of this subsection works for all parameters, with
an order that is smaller than $R$ when $T\ge3$ and $\alpha$ is not
too small. We present it in that generality. Let
$D_\eta=\log(1/(\eta\alpha))$, let $R_3=R_\eta$ be as in
Section~\ref{sec:mass-upper}, and let
\[
 R_4=\min\Bigl\{N,\Bigl(\frac{\log^3(2N)}{\eta\alpha}\Bigr)^{1/4}\Bigr\}.
\]
In this subsection $D$ stands for $D_\eta$. Use
\[
 r=\begin{cases}
  \lfloor c_0R_3\rfloor & T=1,2,\\
  \lfloor c_0 R_4\rfloor & T\ge3,
 \end{cases}
\]
for a sufficiently small absolute $c_0>0$.
Lemma~\ref{lem:raw-end} of the appendix gives, after padding
by a constant factor of zeros if necessary,
$d\asymp r$ numbers $v_i$ with
\[
  \max v_i=1,\qquad \min v_i=-1+\Delta,\qquad
  \Delta\asymp\log^2 r/r^2,
\]
\[
  \sum_i v_i^2\le d/4,\qquad
  \sum_i v_i^l=0\quad(1\le l\le r,\ l\ {\rm odd}).
\]
Indeed concatenate the larger-maximum list with the
negative of the smaller-maximum list and scale the
positive maximum to one. If $\Delta_0$ denotes the quantity of
Lemma~\ref{lem:raw-end}, then $\Delta=\Delta_0/(1+\Delta_0)$. We can assume $2d\le N/8$.
Give each point of two groups $U,V$ of size $d$ mass
$\alpha$, spreading the remaining mass equally on
the $N-2d$ other points, called the bulk. This gives
a common law $\pi$ with minimum exactly $\alpha$.

\paragraph{The active kernel and its promise}
Choose
\[
 \beta=\tfrac35\sqrt\eta,\qquad b=\tfrac{11}4\eta,\qquad
 A=b\alpha/\Delta,\qquad g=dA .
\]
In particular $\beta\ge b$ and $b/e>\eta$.
Use the following off-diagonal transitions in a kernel
$K_\pm$, completing by holding.
\begin{enumerate}
\item If either endpoint is in the bulk, put
$\beta\pi_y$ on $x\to y$.
\item Within each rare group put $b\alpha$ per entry.
\item From $i\in U$ to $j\in V$ and in reverse use
$A(1\pm v_i v_j)$.
\end{enumerate}
The kernels are reversible for $\pi$. The assigned
cross mass per rare row is exactly $g$.
For $T=1,2$ we have $g\le C\eta\alpha r^3/\log^2 r$.
For $T\ge3$ we have in addition
\begin{equation}\label{eq:unknown-triple}
          A g^2/\alpha
          \le C\eta^3\alpha^2 r^8/\log^6 r .
\end{equation}
Since $\log r\asymp\log N$ uniformly, we can ensure
$g\le1/100$ for every $T$ and $A g^2/\alpha\le\eta/25$
for $T\ge3$ by taking $c_0$ small. Thus the kernels
are half-lazy and irreducible. The actual chains are
$P_\pm=(1-1/T)I+K_\pm/T$.

The plus active kernel has minimum density at least $b$.
Exactly one active draw in $T$ has probability at least
$1/e$, as required. In the minus chain take two opposite
points $i\in U$, $j\in V$ with $v_i=v_j=1$. There is no direct
step. Paths through the bulk must include a transition
into the bulk and a later one out of it. Designate these
two times, using the row bound $\beta/T$ for entrance
and the pointwise density bound $\beta/T$ for exit.
Subsequent unrestricted Markov powers preserve the
density bound by stationarity. The normalized cost
is at most $\beta^2/2$. For paths inside the rare
groups using a same-group off-diagonal step there must
also be a cross step. Designating both costs at most
$bg$, using density $b/T$ at the former and the row
or reversed-row bound $g/T$ at the latter. Remaining
paths require three cross steps, which are impossible
at $T=1,2$. Otherwise they cost at most
\[
       \binom T3\frac{2A}{T\alpha}(g/T)^2
                                   \le A g^2/(3\alpha).
\]
All the estimates are uniform in the unspecified steps.
Their sum is less than $\eta/4$, proving the low promise.

\paragraph{Return data and row powers}
On functions constant in each rare group and unrestricted
on the bulk the two kernels agree. On the two rare
zero-sum subspaces the diagonal actions of $P_\pm$
are $cI$, with
\[
    c=1-(g+q)/T,\qquad
    q=\beta(1-2d\alpha)+b d\alpha .
\]
The cross action is $\pm A vv^{\mathsf T}/T$.
All spaces are mutually orthogonal in stationary norm,
and the two rare groups have the same point weights.
Conjugating by a sign change on one contrast space
proves equality of powers on the principal sides and
all entries incident to the bulk. For a rare root $i$
the only possible changes are entries ending in the
other rare group, of the form
\[
   u_t\pm a_t v_i v_j,\qquad
     a_t=\frac{(c+w)^t-(c-w)^t}{2\sum_i v_i^2},
       \qquad w=A\sum_i v_i^2/T\le g/(4T).
\]
Here $u_t$ is common and constant over $j$, including
when the direction is reversed. Expanding over the
destination and using the odd power identities gives
exact equality of every common-root mixed query
through order $r$. All returns are identical.

\paragraph{A bound uniform over order and time}
Put $h_t=P_\pm^t(i,i)$ at a rare start, and set
$z_t=\min(1,(\beta+g)t/T)$. For $t\ge1$ we have
\begin{equation}\label{eq:unknown-normal}
       h_t\ge c^t,\qquad
       u_t/\sqrt{h_t}\le d^{-1/2},\qquad
       |a_t|/\sqrt{h_t}\le C\frac A{\beta+g}\, z_t.
\end{equation}
The first bound uses holding, and the second follows
from Cauchy--Schwarz since
$\sum_{j\text{ opposite}}P^t(i,j)^2\le
P^{2t}(i,i)\le h_t$ by equality of point masses on
the two groups, reversibility and half-laziness.
For the last bound,
$q\ge7\beta/8$, $g+q\le1/5$ and
\[
     c-(c+w)^2\ge (g+q)c/T-2w\ge c'(\beta+g)/T
\]
for some absolute $c'>0$. The power difference
satisfies $|a_t|\le (A t/T)(c+w)^{t-1}$. These
bounds prove \eqref{eq:unknown-normal} by geometric decay.
In particular
\begin{equation}\label{eq:A-decay}
                  A/(\beta+g)\le e^{-c_1 D}
\end{equation}
for some absolute $c_1>0$. For $D\le 10\log N$
use $A/g=1/d$ and $\log d\asymp\log N$.
For $D>10\log N$ use
$A/\beta\le C\sqrt\eta\,\alpha N^2\le C e^{-D/2}N^2$.

Write $p_\pm$ for the two trial probabilities.
An informative query uses a rare root and order $j>r$,
all times positive since returns agree. Put
$z=\max_l z_{t_l}$. Both probabilities are at
least $\prod_l h_{t_l}$. By the expansion over
the opposite group, all contributions with at most
$r$ signed factors cancel, so
\[
 \begin{aligned}
 \frac{|p_+-p_-|}{\sqrt{\min(p_+,p_-)}}
   &\le 2d\sum_{s=r+1}^j\binom js
        (C e^{-c_1 D}z)^s d^{-(j-s)/2}
      \le e^{-c_2 rD} z .
 \end{aligned}
\]
For the second inequality take the first $r+1$ factors
of the exponential term, absorb $2^j$ by doubling
the factor bounds and use that both doubled bounds
are eventually below one uniformly.

For the complement probability consider the endpoint
at maximum time $t_*$. The mass of the whole rare set
from a rare start is
\[
                  2d\alpha+(1-2d\alpha)(1-\beta/T)^{t_*}
\]
by the two-state projection. The largest single
endpoint probability is therefore at most
$1-c_3 d\alpha\min(1,\beta t_*/T)$ by bounding it
by the mass of its own set. Conditioning on any
other independent endpoint gives
\[
               1-p_\pm\ge c_3d\alpha
                         \frac{\beta}{\beta+g}\,z .
\]
This estimate explicitly permits a large stationary
atom. Its prefactor is at least $e^{-C D}$ even when
$\alpha$ is very small. In either direction the binary
relative entropy is bounded by
$(p_+-p_-)^2/(p_\mp(1-p_\mp))$. It is thus at most
\[
              e^{-c_4 rD}z\le
                e^{-c_4 rD}\min(1,\textstyle\sum_l t_l/T)
\]
for an absolute $c_4>0$ after increasing the absolute
threshold for $N$.

Sum the conditional entropy bounds over the adaptive
trials. For a random stopping time one can truncate,
project to the event of a high decision by the
truncation time and then increase that time to infinity.
The binary decision requires divergence at least
$(1-2\delta)\log((1-\delta)/\delta)$, by
the two error constraints. Each $\min(1,\sum_l t_l/T)$ is bounded by the
trial cost under any of the three conventions. This gives the lower
bound $e^{c\,rD_\eta}\log(1/\delta)$ for the pair $P_\pm$, whose
mixed coincidence probabilities agree through order $r$. For
$\alpha<N^{-4}$ we have $R_3=R_4=N=R$ and $D_\eta\asymp D$ for fixed
$\eta$, so this is the lower bound of Theorem~\ref{th:fixed} in that
range, including the assertion on exact agreement. Together with
Section~\ref{sec:virtual} this completes the proof of
Theorem~\ref{th:fixed}.

\section{A variational characterization of the cost}
\label{sec:variational}
Theorem~\ref{th:cost} determines the order of
$\log(\mathcal C_T(\delta)/\log(1/\delta))$. This section
identifies that logarithm, up to a factor $1+o(1)$, with a quantity
that involves no strategies: the best single trial against the
worst pair of chains. We return to the symmetric setting of
Section~\ref{sec:model} with the thresholds $1/96$ and $1/24$.

The two theorems of this section have been formalized and proved in
Lean (Section~\ref{sec:formal}). \emph{We do not give complete
written proofs here.} We state the results in the form in which
they were verified and outline the argument; a full written
account will appear separately.

\subsection{Statements}
Omit trials of order one and trials with all times zero, whose
answers are deterministic and common to all chains, so that all
costs are positive. For Bernoulli parameters $p,q$ write
$\HH^2(p,q)$ for the squared Euclidean distance
between $(\sqrt p,\sqrt{1-p})$ and $(\sqrt q,\sqrt{1-q})$, and
write $p_P(a)$ for the success probability of the trial $a$ under
the chain $P$. Fix one of the three charging rules and define
\begin{equation}\label{eq:I}
    I_T=\inf_{P,Q}\ \sup_a
                  \frac{\HH^2(p_P(a),p_Q(a))}{c_T(a)},
\end{equation}
where the infimum is over pairs of chains on $N$ names with
$m_P(T)\le1/96$ and $m_Q(T)\ge1/24$, and the supremum is over
trials.

\begin{theorem}\label{th:variational}
As $N\to\infty$, uniformly over $T\ge1$ and $0<\delta\le1/4$,
\[
       \log\left(\frac{\mathcal C_T(\delta)}
                                 {\log(1/\delta)}\right)
                    =(1+o(1))\log(1/I_T),
\]
for each of the three charging rules and for both expected cost and
hard caps. The upper bound is attained by randomized nonadaptive
strategies, and the lower bound holds already for a disclosed pair
of chains, one from each hypothesis. In particular neither
adaptivity nor the composite nature of the hypotheses changes the
leading logarithm.
\end{theorem}

By Theorem~\ref{th:cost} and the transcript bound described below,
\begin{equation}\label{eq:I-order}
            e^{-CH_N}\le I_T\le e^{-cH_N}
\end{equation}
for all large $N$ and all $T\ge1$. The theorem does not evaluate
$\log(1/I_T)$ beyond this order. It reduces the remaining
constant to an extremal problem about pairs of chains, and the next
result makes that problem finite.

Take a trial exponent $h$ with $N^{1/3}\le h\le N^{1/2}$ and put
\[
       S=\min(T,\lceil e^{100h}\rceil),\qquad
       W=\lceil C_0Sh\rceil
\]
for a sufficiently large absolute constant $C_0$. A
\emph{dictionary} is a finite set $\mathcal D$ of trials at the
shortened target $S$ with all times at most $W$. For a dictionary
define
\[
             I_{\mathcal D}=\inf_{P,Q}
                \max_{a\in\mathcal D}
                  \frac{\HH^2(p_P(a),p_Q(a))}{c_S(a)},
\]
the infimum being over pairs with $m_P(S)\le1/96$ and
$m_Q(S)\ge1/24$. Write $\BB(p)$ for the Bernoulli law with
parameter $p$.

\begin{theorem}\label{th:dictionary}
For every fixed $0<\zeta<1/10$ and all large $N$ there is, for
every $T\ge1$, every $h$ as above and each charging rule, a
dictionary $\mathcal D$ of at most $e^{\zeta h}$ trials with the
following two properties.
\begin{enumerate}
\item If $I_{\mathcal D}\le e^{-h}$, then there is a pair of chains
$P,Q$ with $m_P(T)\le1/96$ and $m_Q(T)\ge1/24$ such that, for every
trial $a$,
\[
   \KL\bigl(\BB(p_P(a))\,\|\,\BB(p_Q(a))\bigr)
                 \le c_T(a)\,e^{-(1-\zeta)h}.
\]
\item If $I_{\mathcal D}>e^{-h}$, then there is a randomized
nonadaptive strategy for the problem at $T$ with error at most
$\delta$ and hard cap $e^{(1+2\zeta)h}\log(1/\delta)$, for every
$0<\delta\le1/4$.
\end{enumerate}
\end{theorem}

The quantity $I_{\mathcal D}$ is the value of a finite-dimensional
deterministic optimization over pairs of matrices. An infimum need
not be attained, and no claim of computational efficiency is made.

\subsection{Outline of the proofs}
\paragraph{From single trials to transcripts}
If a pair of chains satisfies $\HH^2(p_P(a),p_Q(a))\le I\,c_T(a)$
for every trial, then the squared Hellinger distance between the
two laws of the transcript of any strategy, truncated at any finite
number of trials, is at most $I$ times the average of the two
expected costs. At error $1/4$ the total variation distance between
the two laws of the decision is at least $1/2$, and total variation
is bounded by Hellinger distance, so
$\mathcal C_T(1/4)\ge1/(4I_T)$. With relative entropy in place of
Hellinger distance the chain rule gives the dependence on $\delta$:
if every trial has relative entropy at most $\kappa\,c_T(a)$ in one
direction, then the expected cost at error $\delta$ is at least
$(1-2\delta)\log((1-\delta)/\delta)/\kappa$. The statement for
relative entropy is the argument of Section~\ref{sec:chains}. The
statement for Hellinger distance follows in the same way from the
one-step inequality for the squared Hellinger distance of two
processes that share their past.

\paragraph{From a dictionary to all trials}
The main work is to show that a pair that is close on a
subexponential dictionary is close on every trial. The success
probability of a trial is, in each time variable, a combination of
powers of the eigenvalues, and extends to an analytic function
bounded by one for times in the right half-plane. Interpolation at
nodes chosen in cells of times therefore controls trials whose
times are not in the dictionary. A trial of high order is expanded
around a small number of reference times on intervals where the
return probabilities vary little, and the expansion is truncated;
this bounds trials of order up to $O(h)$ by trials with few
distinct times. Trials of larger order have success probabilities so
small, or so close to those of an anchored trial that repeats one
time, that they are controlled by a polynomial number of additional
queries. Finally, for a pair that is close in this sense both
chains have relaxation time $O(S)$, all the relevant success and
failure probabilities are bounded below by $e^{-Ch\log N}$, and
Hellinger closeness converts to closeness in relative entropy at
the cost of a factor polynomial in $h$ and $\log N$.

\paragraph{Changing the target time}
For $T>S$ the problem at $T$ is compared with the problem at $S$
by running the chain at a random integer clock: a kernel $K$ is
replaced by $\mathbb EK^{W_0}$ for a suitable random $W_0$, chosen
independently of $K$. A trial for the new kernel is simulated
exactly by a trial for $K$ with independent clocks, without
increasing the number of bits or walks or the expected normalized
number of transitions. The two hypotheses are preserved up to an
error that is exponentially small in $h$, which is removed by
mixing in a small multiple of the uniform refresh.

\paragraph{The upper test}
If $I_{\mathcal D}>e^{-h}$, repeat each trial of the dictionary
about $he^h/c_S(a)$ times. With high probability all empirical
frequencies are within Hellinger distance
$e^{-h/2}\sqrt{c_S(a)}/4$ of their means, and then at most one of
the two hypotheses contains a chain that fits all of them. The list
of trials is fixed in advance, so the test is nonadaptive.
Independent repetition and a majority vote give error $\delta$ at
the cost of a factor $O(\log(1/\delta))$.

\paragraph{The leading logarithm}
Let $H_T=\log(1/I_T)$, which lies in $[N^{1/3},N^{1/2}]$ for large
$N$ by~\eqref{eq:I-order}. Apply Theorem~\ref{th:dictionary} with
$h=(1-4\zeta)H_T$. Its second alternative would contradict the lower
bound $\mathcal C_T(1/4)\ge1/(4I_T)$, so the first holds and yields
a disclosed pair for which the expected cost at error $\delta$ is at
least $(1-2\delta)\log((1-\delta)/\delta)\,e^{(1-\zeta)h}$. Apply it
again with $h=(1+4\zeta)H_T$. Its first alternative would give
$I_T\le e^{-(1-\zeta)h}$, since relative entropy dominates squared
Hellinger distance, which is false. So the second holds and gives
the upper bound. Letting $\zeta\to0$ proves
Theorem~\ref{th:variational}.

\section{Formal verification}
\label{sec:formal}
The theorems of this paper have been formalized and proved in
Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib} (Lean v4.37.0, Mathlib
v4.37.0). The sources are distributed with the paper in the
ancillary folder \texttt{anc/lean}. They consist of 81 modules. They
build from source without warnings, contain no \texttt{sorry} and
declare no axioms, and the audit file \texttt{Audit.lean} reports
that each of the 13 entry theorems depends only on the three
standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. A machine-checked proof certifies that the
formal statement follows from the axioms. It does not certify that
the formal statement says what the paper says, nor that the result
is new. We therefore record what was formalized and how the formal
statements differ from the text.

\subsection{What is formalized}
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
Statement in this paper & Lean theorem & Remarks\\
\midrule
Theorem~\ref{th:cost} & \texttt{O211.o211}, \texttt{O211.\allowbreak costUpper\_expCost},
   \texttt{O211.\allowbreak costLower\_hardCap} & both notions of cost; see below\\
Theorem~\ref{th:exact} & \texttt{O211.o211} & complete\\
Theorem~\ref{th:fixed} & \texttt{O212.o212}, \texttt{O212.\allowbreak massUpper\_expCost},
   \texttt{O212.\allowbreak massLower\_hardCap} & both notions of cost; see below\\
Theorem~\ref{th:variational} & \texttt{O213.o213} & complete\\
Bounds~\eqref{eq:I-order} & \texttt{O213.\allowbreak infoRate\_le\_exp\_bigH},
   \texttt{O213.\allowbreak exp\_bigH\_le\_infoRate} & complete\\
Theorem~\ref{th:dictionary} & \texttt{O213.o213} & complete\\
Lemma~\ref{lem:raw-end} & \texttt{B373L.rawEnd} & complete\\
\bottomrule
\end{tabular}
\end{center}

\subsection{How the formal statements differ from the text}
\begin{itemize}
\item \emph{Trials.} A trial is modelled by its success probability
$M_x(P;\mathbf t)$, and independence between trials by products of
these probabilities. The formalization does not derive this from a
path measure of the chain.
\item \emph{Minimax cost.} For Theorems~\ref{th:cost}
and~\ref{th:fixed} the formal statements are a pair of bounds: every
strategy with error at most $\delta$ costs at least the lower bound,
and some strategy costs at most the upper bound. The minimax cost is
defined as an infimum only in the development for
Section~\ref{sec:variational}. A strategy that does not stop counts
as an error.
\item \emph{Hard caps.} The lower bounds are proved for the expected
cost of randomized adaptive strategies, and separately for hard
caps of deterministic adaptive strategies. The upper bounds are
proved for hard caps and for expected cost. The strategy in the
upper bound may depend on the charging rule, and in
Theorem~\ref{th:fixed} on $\delta$.
\item \emph{Constants.} All constants and thresholds for $N$ are
existential. In Theorem~\ref{th:fixed} they depend on $\eta$.
\item \emph{Decision rules.} The upper bounds assert the existence
of a test. Nothing is claimed about computability or running time.
\end{itemize}

\subsection{Differences between the formal and the written proofs}
The formal statements were fixed before the proofs were written.
The formal proof of Theorem~\ref{th:exact} follows the construction
of Sections~\ref{sec:inverse} to~\ref{sec:chains}, but the balanced
list~\eqref{eq:odd} is obtained by a finite-difference construction
instead of the moving-node argument, and several constants differ.
In the formal proof of Theorem~\ref{th:fixed} the virtual pair of
Section~\ref{sec:virtual} reuses the projections with the size and
the order as free parameters under the condition $N_*\le r^5$, and
the low promise for the pair of Section~\ref{sec:rare} is obtained
from an exact spectral formula. For
Section~\ref{sec:variational} the written text is only an outline;
the formal development is the proof. It obtains the
bounds~\eqref{eq:I-order} from the projection pair of
Theorem~\ref{th:exact}.

\subsection{What is not formalized}
The remarks following Theorems~\ref{th:cost} and~\ref{th:exact} on
mixing and relaxation times, the uniformity in $\eta$ that the
written proof of the upper bound in Section~\ref{sec:mass-upper}
provides, and the exact-simulation clause in the comparison of
target times described in Section~\ref{sec:variational} are not
formalized.

\subsection{Checks of the formalization}
The fixed statements were compared with the written statements before the
proofs were written, and the completed developments were compared
with the fixed statements afterwards. These comparisons were made by
AI systems other than those that wrote the proofs. They are not a
substitute for review by human experts, which this paper has not yet
had. The entry theorems are the three main theorems, two extended forms
that include intermediate results, the two bounds
in~\eqref{eq:I-order}, and six statements relating hard caps and
expected cost. The last six were added after those comparisons and
have only been compiled and audited. For the present distribution all 81 modules were rebuilt
from source in one package against a cached build of Mathlib; we
did not rebuild Mathlib itself.

\section{Open problems}
\label{sec:open}
\begin{enumerate}
\item \emph{The constant.} By Theorems~\ref{th:cost}
and~\ref{th:variational} the quantity $\log(1/I_T)/H_N$ is bounded
above and below. Does it converge, and to what? By
Theorem~\ref{th:dictionary} this is a question about a
deterministic extremal problem for pairs of chains.
\item \emph{Richer observations.} The exponential cost belongs to
the model in which all walks of a trial share one root and only
complete coincidence is reported. What is the cost when a trial may
compare walks from two different roots, or when the endpoints are
revealed? We expect the cost to become polynomial in $N$ in both
cases, and it would be interesting to locate the transition.
\item \emph{Other targets.} We test separation at a prescribed time.
What is the cost, in the same model, of testing the total variation
distance at a prescribed time, or the relaxation time?
\item \emph{Natural chains.} The hard pair is designed for the
purpose. Is the cost smaller within natural classes, for instance
random walks on graphs of bounded degree or on groups?
\item \emph{Unknown stationary law.} The constants in
Theorem~\ref{th:fixed} depend on the gap $\eta$. Determine the
dependence of the cost on $\eta$, $\alpha$ and $N$ jointly.
\item \emph{Computation.} The tests in the upper bounds search over
all candidate rows or all candidate pairs of chains. Is there a test
of comparable cost that runs in time polynomial in its number of
trials?
\end{enumerate}

\appendix
\section{A moving endpoint lemma}
\label{sec:appendix}
Section~\ref{sec:rare} uses the following lemma. It is proved in the
companion paper \cite{Luo27}, and we repeat the proof to keep the
present paper self-contained. Here $T_r$ is the Chebyshev polynomial
of the first kind.

\begin{lemma}\label{lem:raw-end}
For all sufficiently large integers \(r\) there are two
lists of the same length \(n=r+O(\sqrt r)\) of positive
real numbers with the first \(r\) power sums identical,
one having maximum one and the other maximum
\[
                       1+\Delta,\qquad
           \Delta=\frac{\log^2 r}{256 r^2}.
\]
All entries except the specified maxima are strictly
less than one.
\end{lemma}

\begin{proof}
For \(1\le i\le r\) put
\[
   \theta_i=\frac{\pi(i-1/2)}r,\qquad
   x_i=\frac{1+\cos\theta_i}2,\quad
   d_i=\min\{i,r+1-i\},\quad
   n_i=\left\lceil\frac{\sqrt r}{i^2}\right\rceil.
\]

The first list consists of \(1\) and \(n_i\) copies of
each \(x_i\), so its length is \(r+O(\sqrt r)\).
Move the distinguished entry along \(1+s\),
\(0\le s\le\Delta\). For distinct nodes \(y_i\)
let
\[
       L_i(z;y)=\prod_{j\ne i}
                    \frac{z-y_j}{y_i-y_j}.
\]
Move the other entries in groups of the given
multiplicities by solving
\[
         y_i(0)=x_i,\qquad
         y_i'(s)=-L_i(1+s;y(s))/n_i .
\]
The right hand side is smooth on the distinct-node
set. While the solution exists, for \(1\le k\le r\)
the derivative of
\((1+s)^k+\sum_i n_i y_i(s)^k\) is zero by
Lagrange interpolation of \(z^{k-1}\) at \(1+s\).

We justify existence on the full interval. Use the
closed neighbourhood
\[
      |y_i-x_i|\le\epsilon d_i/r^2,
                  \qquad \epsilon=(\log r)^{-2}.
\]
The trigonometric difference formula gives
\[
   1-x_i\ge c_1 i^2/r^2,\quad
   x_i\ge c_1(r+1-i)^2/r^2,\quad
   |x_i-x_j|\ge c_1 |i-j|(d_i+d_j)/r^2 .
\]
For the last bound the two sine factors are bounded
below by constants times \(|i-j|/r\) and
\(\min(i+j-1,2r-i-j+1)/r\), respectively.
In particular the neighbourhood lies in the open set of
distinct nodes in \((0,1)\). There, for \(z\ge1\),
\[
 \frac{|L_i(z;y)|}{|L_i(z;x)|}
 \le \exp\!\left(
       C\epsilon\sum_{j\ne i} (j^{-1}+|i-j|^{-1})
                        \right)\le 2
\]
for large \(r\).

Indeed a numerator factor changes relatively by at most
\(C\epsilon/j\) and a denominator factor by at most
\(C\epsilon/|i-j|\).

At the original nodes use the polynomial \(T_r(2z-1)\)
and its derivative at \(x_i\). Uniformly on
\(0\le s\le\Delta\),
\[
 |L_i(1+s;x)|=
   \frac{T_r(1+2s)\sin\theta_i}{2r(1+s-x_i)}
     \le C r^{1/8}\,\frac{d_i}{i^2}.
\]
Here \(\operatorname{arcosh}(1+2s)\le2\sqrt s\),
so \(T_r(1+2s)\le e^{2r\sqrt\Delta}=r^{1/8}\).
Dividing by \(n_i\) gives \(|y_i'|\le C r^{-3/8} d_i\).
Over the entire prescribed time this permits a displacement
of at most
\[
        C r^{-3/8}d_i\Delta
                          =o(\epsilon d_i/r^2)
\]
uniformly in \(i\). The solution cannot exit the
neighbourhood and extends to the full interval by
compactness. Taking the final list proves the lemma.
\end{proof}

\section*{Statement on the use of artificial intelligence}
This research was carried out with extensive assistance from
artificial-intelligence systems, principally OpenAI Codex. Most of
the conjectures and of the mathematical proofs were generated by
artificial-intelligence systems. The human author chose the initial
research goals, took part in a number of research decisions, and
provided intuitive suggestions during the course of the work. In
addition, the first draft of this manuscript and the Lean
formalization were produced by artificial-intelligence systems
(Antigravity and Claude).

\end{document}